\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Nested cutoffs for one-round cycle coloring},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Prb}{\mathop{\rm Pr}}

\newcommand{\Qset}{\mathcal Q}
\newcommand{\Snest}{S_{\mathrm{nest}}}
\begin{document}
\begin{center}
{\LARGE\bfseries Nested cutoffs for one-round cycle coloring\par}
\medskip
{\large \href{https://orcid.org/0009-0002-9326-9895}{Sarvesh Kapre}}\par
{\small Preprint v2 \enspace $\cdot$ \enspace Partial result \enspace $\cdot$ \enspace 12 December 2026}
\end{center}
\begin{abstract}
On an oriented cycle each vertex colors itself from its own random letter and those of its two neighbors. We extend the recursive cutoff of Flin, Raevskaya, Stimpert, Suomela and Yang to an arbitrary finite sequence of centered substitutions. We determine the exact supremum for these centered rules. A second construction uses unequal intervals and inverts the inner color. With just seven random bits per vertex it beats every centered rule. With 24 bits it cuts a fraction greater than $0.758841614915536$ of the edges in expectation. We also prove an alternating compression theorem for arbitrary finite windows. The optimum over all one-round rules remains open.
\end{abstract}

\section{The problem and the bound}
Let $W,X,Y,Z$ be independent letters with the same law and let $f$ be a measurable binary rule on triples. Define
\[
 D(f)=\Prb\{f(W,X,Y)=1,\ f(X,Y,Z)=0\},\qquad
 C(f)=\Prb\{f(W,X,Y)\ne f(X,Y,Z)\}.
\]
The two outputs have the same marginal, so $C(f)=2D(f)$. These four letters describe any edge of an oriented cycle of length at least four. With uniform real letters in $[0,1]$, write $\lambda_3=\sup_f D(f)$ as in \cite[eqs.~(1)--(2)]{mn}. Borel rules suffice since changing either window on a null set leaves both probabilities unchanged.

Flin et al.\ \cite{flin} give $0.75882<2\lambda_3\le0.76121$. Their formal construction \cite{code} has cut rate $1-94835/393216=0.7588221232096\ldots$ We improve this lower bound in two steps.

\begin{theorem}\label{th:main}
Let $\rho$ be the unique positive root of $3\rho^3+3\rho^2+3\rho=1$. Over the finite nested rules of Section~\ref{sec:rule}, with uniform letters, the supremum of $C$ is
\[
 \Snest=\frac{37-9\rho^2}{48}=0.7588243785854181429\ldots\ \le 2\lambda_3.
\]
A centered 24-bit rule of Section~\ref{sec:bits} has $0<\Snest-C(f)<3.6\cdot10^{-16}$.
\end{theorem}
\begin{theorem}\label{th:unequal}
The unequal intervals and color inversions of Section~\ref{sec:unequal} yield
\[
 \Snest < \frac{6365545}{8388608}=C(f_7)
 < 0.758841614915536 < C(f_{24})\le 2\lambda_3.
\]
Here $f_j$ uses $j$ independent random bits at each vertex.
\end{theorem}
The best centered rate therefore falls strictly short of the unrestricted optimum. The latter remains unknown. This second theorem is the addition in version 2.

\newpage
\section{Alternating compression}
Flin et al.\ \cite[Section 4]{flin} use monotonicity as a search restriction. The following result justifies this choice for the full uniform model. In particular, the words may have repeated letters.
\begin{theorem}\label{th:compress}
Let $A$ be a set of length-$k$ words over an ordered alphabet of $q\ge1$ letters. There is a set $B$ of the same size with at least as many one-to-zero shifts, such that membership is preserved by decreasing an even-indexed letter or increasing an odd-indexed letter. Indexing starts at zero.
\end{theorem}
\begin{proof}
On words of length $k+1$ take two events, membership in $A$ of the first and last $k$ letters, respectively. For each coordinate in order, fix the other letters. Move the first event to an initial segment on the line and the second to a final segment, reversing directions on odd coordinates. If the two line sizes are $p,s$, the number in the first event alone becomes $\min(p,q-s)$, the largest possible value.

Intrinsic position $j$ is processed at time $j$ in the first event and at time $j+1$ in the second. The opposite directions cancel the parity change. An unused coordinate leaves its event unchanged. Thus both windows end with the same set $B$. Later operations preserve earlier orders since nested sections compress to nested segments.
\end{proof}

\section{The centered nested family}\label{sec:rule}
Write $\Qset_q=\{0,\ldots,q-1\}$ and $q=2l+m$, where $l,m\ge0$. Split the alphabet in order into $L,M,H$ of sizes $l,m,l$. Put $t=l+m$. Given a rule $g$ on $m$ letters, the extension $f$ accepts $(x,y,z)$ according to the following conditions.
\begin{center}
\begin{tabular}{cl}
\hline
Center & Condition for output one\\ \hline
$y\in L$ & $x,z<t$ and either $x\le y$ or $z<y$\\
$y\in M$ & $x,z<t$ and either $x\in L$, $z\in L$, or $g(x-l,y-l,z-l)=1$\\
$y\in H$ & $x<t$ or $z<t$\\ \hline
\end{tabular}
\end{center}
Use $g$ only on $M^3$. Start at the empty alphabet and extend finitely many times, keeping a positive final size. The unequal tie conventions in the first row are deliberate.
\begin{center}
\includegraphics[width=.85\linewidth]{slices.pdf}\\[-2pt]
\small Dark cells give one, light cells zero and gold repeats the rule. The first slice shows a representative low center. Boundaries are schematic.
\end{center}

\newpage
\section{Exact counting}
For a $q$-letter rule set $T(f)=q^4 C(f)$, the integer count of cut shifts. Let $A(x,y)$ count letters $z$ for which $f(x,y,z)=1$ and let $B(x,y)$ count letters $w$ for which $f(w,x,y)=1$. Conditioning on the shared letters gives
\[
 T(f)=\sum_{x,y\in\Qset_q} P_q(A(x,y),B(x,y)),\qquad
 P_q(u,v)=q(u+v)-2uv .
\]
For the empty rule put $T=0$. The following identity reduces each extension to a constant number of operations on integers.

\begin{lemma}\label{lem:count}
For the extension in Section~\ref{sec:rule} one has
\begin{align*}
 3T(f)&=3T(g)+G(l,m)-2lm,\\
 G(l,m)&=\tfrac14\big(9q^4+mq^3-3m^2q^2+3m^3q-10m^4\big),
 \qquad q=2l+m.
\end{align*}
\end{lemma}
\begin{proof}
If both shared letters are high, both counts are $t$. If exactly one is high, the counts are $0,q$ in some order. These cases give $2tl^3+2tlq^2$ in total.

If both shared letters lie in $M$, the two counts are $l+u,l+v$ for the corresponding counts of $g$. The identity
\[
 P_q(l+u,l+v)=2lt+P_m(u,v)
\]
gives $2ltm^2+T(g)$ from the middle square. In particular no information about the shape or bias of the inner rule is needed.

It remains to consider $x,y<t$ with $h=\min(x,y)<l$. For $x=h\le y$ the counts are $(t,h+1)$ and there are $t-h$ pairs. For $y=h<x$ they are $(h,t)$ and there are $t-h-1$ pairs. Their total is
\begin{align*}
 &\sum_{h=0}^{l-1}\big[(t-h)P_q(t,h+1)+(t-h-1)P_q(h,t)\big]\\
 &\hspace{1.5em}=tq(t^2-m^2)-m\left(tl^2-\frac{2l(l^2-1)}{3}\right).
\end{align*}
Indeed, the summand is $(2t-2h-1)tq-m\big(2h(t-h-1)+t\big)$. Summing the constant, linear and quadratic terms gives the displayed value. Adding the four regions and substituting $t=l+m$ proves the formula.
\end{proof}

The degree-four term is homogeneous under scaling of the alphabet. The finite penalty $2lm$ has degree two. This difference is the reason a finite rule can approximate the sharp bound so closely.

\newpage
\section{The centered supremum}
Write $U=(37-9\rho^2)/48$. The cubic in Theorem~\ref{th:main} is strictly increasing on the nonnegative axis and changes sign between zero and one after subtraction of one. Thus $0<\rho<1$. For real $a,b\ge0$ put $Q=2a+b$. Expanding and using the cubic gives the identity
\begin{align}
 16\big[3U(Q^4-b^4)-G(a,b)\big]
 &=2a(b-\rho Q)^2\big[2a(3+9\rho^2)+12\rho Q\big].\label{eq:gap}
\end{align}
The right side is nonnegative. Lemma~\ref{lem:count} now gives
\[
 3T(f)\le 3T(g)+3U(q^4-m^4).
\]
Summing down the layers proves $\Snest\le U$.

\subsection*{The reverse bound}
Multiplying every width in a rule by an integer $n\ge1$ multiplies its alphabet size by $n$ and its cut count by at least $n^4$. This follows by induction from Lemma~\ref{lem:count}, since the subtracted term scales by $n^2$.

Take integers $a\ge0$, $b\ge1$. Start with any nested rule of rate $c$ on $s>0$ letters. Scale its widths by $b$ and prepend a new outer width $sa$. The resulting alphabet has size $sQ$. Its count, divided by $s^4$, gives
\[
 3\Snest Q^4\ \ge\ 3b^4 c+G(a,b)-2ab/s^2
             \ \ge\ 3b^4 c+G(a,b)-2ab .
\]
Taking the supremum over starting rules yields
\[
 G(a,b)-2ab\le3\Snest(Q^4-b^4).
\]
For real $a\ge0$, $b>0$, apply this inequality to $\lceil na\rceil,\lceil nb\rceil$, divide by $n^4$ and let $n$ tend to infinity. The penalty vanishes, giving $G(a,b)\le 3\Snest(Q^4-b^4)$. Set $a=(1-\rho)/2$ and $b=\rho$. Now $Q=1$, so \eqref{eq:gap} gives equality with $3U(1-\rho^4)$ on the left. Since $1-\rho^4>0$, it follows that $U\le\Snest$.

\subsection*{Transfer to continuous seeds}
For independent real seeds in $[0,1)$ apply $x\mapsto\lfloor qx\rfloor$ before the rule. The $q$ bins have equal measure and the four binned letters are independent. The endpoint $1$ is immaterial. Thus every finite rate is attained in the continuous model, and taking the supremum gives $\Snest\le2\lambda_3$. This completes the algebraic part of Theorem~\ref{th:main}.

\newpage
\section{A centered rule with 24 bits per vertex}\label{sec:bits}
Use the following outer widths, listed from the outside inward,
\[
\begin{gathered}
6265648,\ 1585689,\ 401300,\ 101560,\ 25702,\ 6505,\ 1646,\\
417,\ 105,\ 27,\ 7,\ 1,\ 1 .
\end{gathered}
\]
Their doubled sum is $2^{24}$. At each stage the remaining middle size is the current alphabet size minus twice the current width. The choices approximate the ratio $m/q=\rho$. The integer recurrence gives $T=60120261186351127714530146680$, so
\[
 C(f)=\frac{T}{2^{96}}=\frac{7515032648293890964316268335}{9903520314283042199192993792}.
\]
This exceeds $1-94835/393216$ by about $2.25538\cdot10^{-6}$. Substitution of the rational endpoints $0.25307658654159946227$ and $0.25307658654159946228$ into the cubic brackets its root. Consequently
\[
 0.7588243785854181429 < \Snest < 0.7588243785854181430.
\]
Comparison with the fraction above gives the error claimed in Theorem~\ref{th:main}.

\subsection*{Verification and attribution}
The Lean 4.33.1 sources check the finite compression theorem, the count of literal four-letter shifts, the conversion to iterated real integrals, the exact centered supremum and both constructions in Section~\ref{sec:unequal}. The quantity \texttt{NestedCut.lambda3} uses Borel rules on real triples and iterated integrals over the unit interval. The equivalence with the measurable-set formulation in \cite{mn} follows by Borel representatives and Fubini's theorem.

The construction builds on the recursive cutoff of \cite{code}. Its centered split has $t=5/8$ and the inner cutoff is at $17/32$. Here the widths vary and ties have an explicit finite convention. Sarvesh Kapre directed the research project. OpenAI Codex developed the arguments, wrote the formal proofs and drafted the manuscript. No external review or claim of historical priority is implied.

\newpage
\section{Unequal intervals and color inversion}\label{sec:unequal}
Give $L,M,H$ sizes $l,m,h$, where $q=l+m+h$ and $t=l+m$. Use the table in Section~\ref{sec:rule} with a single change. On $M^3$ return the complement of the inner rule $g$. For a list of pairs $(l,h)$ read from the outside inward, $m$ is the sum of both entries of every later pair. The final layer has $m=0$.

Why invert the color? With equal outer widths, the inner rule contributes only its cut count. With unequal widths, its number of ones matters too. Inverting the color preserves the inner cut count while swapping ones and zeros. We track this effect by replacing the coefficient $q$ in $P_q$ with a variable integer $k$. Define
\[
 W_k(f)=\sum_{x,y\in\Qset_q} P_k(A(x,y),B(x,y)),
 \qquad P_k(u,v)=k(u+v)-2uv .
\]
In particular $W_q(f)=T(f)$. Define $r=k-2l$ and
\begin{align*}
 J_k={}&3tk(t^2-m^2)+(k-2t)\big(3tl^2-2l(l^2-1)\big)\\
       &+6l(k-l)m^2+6thkq+6h^2t(k-t).
\end{align*}
The recursion is
\[
 3W_k(f)=J_k+6(r-m)m^3+3W_{2m-r}(g).
\]
Indeed, the sum over the low strip in Section 4 gives the first line of $J_k$ after replacing $q$ by $k$ in the weight. The two high regions give the last two terms, since their weights are $kq$ and $2t(k-t)$. In the middle square use
\begin{align*}
 P_k(l+u,l+v)&=2l(k-l)+P_r(u,v),\\
 P_r(m-u,m-v)&=2m(r-m)+P_{2m-r}(u,v).
\end{align*}
There are $m^2$ such pairs. This proves the recursion, with value zero on an empty alphabet. The transfer to real seeds is unchanged.

\subsection*{Two layers suffice to separate the families}
Take $(l,h)=(45,48)$ and then $(20,15)$. The outer alphabet has size 128, and its middle interval has size 35. Starting with $k=128$, the next weight is $2\cdot35-(128-90)=32$. The recursion gives
\[
 C(f_7)=\frac{203697440}{128^4}=\frac{6365545}{8388608}
       =0.7588320970535\ldots
\]
This exceeds the upper endpoint for $\Snest$ in Section~\ref{sec:bits}. In particular any search restricted to the centered family misses better rules.

\newpage
\subsection*{An explicit 24-bit construction}
For $f_{24}$ use the following pairs in row order, from left to right.
\[
\begin{array}{rrrr}
 (5786189,6252645)&(1297502,1914243)&(418036,616741)&(134685,198705)\\
 (43393,64020)&(13981,20626)&(4504,6646)&(1451,2141)\\
 (468,690)&(151,222)&(48,72)&(16,23)\\
 (5,7)&(2,2)&(0,1)&(1,0)
\end{array}
\]
The entries sum to $2^{24}$. The recursion gives
\begin{align*}
 T(f_{24})&=60121626789114952960138160098,\\
 C(f_{24})&=\frac{30060813394557476480069080049}{39614081257132168796771975168}\\
           &=0.7588416149155369\ldots
\end{align*}
This completes the proof of Theorem~\ref{th:unequal}. The construction improves on $1-94835/393216$ by approximately $0.0000194917$. It leaves a gap of about $0.00237$ to the upper bound $0.76121$ of \cite{flin}.

\subsection*{How to check the improvement}
The Lean theorem \texttt{NestedCut.Unequal.peel\_layer} proves the weighted layer identity before inversion. The theorem \texttt{total\_flip} gives the inversion formula. The pair list is an explicit input to \texttt{score3\_count}, which proves the recursion counts literal four-letter shifts. The declarations \texttt{beyond\_centered} and \texttt{flipped\_bound} give the strict separation and the stronger lower bound, respectively.

A separate integer check counts the accepted triples at each layer instead of passing a variable weight. It also enumerates all triples of the seven-bit alphabet to compute both conditional counts directly. Neither calculation assumes optimality of the chosen widths.

\subsection*{Version history}
The \href{https://github.com/sarveshkapre/discoveries/blob/4a9357897dd69d2e9802489aa3e67d0f0a279989/solves/nested-cycle-cuts/paper.pdf}{first version} established the centered supremum, its finite approximation and alternating compression. Version 2 retains those results and adds the strict improvement with unequal intervals. Both versions are partial results on the same problem.

\end{document}